\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdfauthor={Christopher D. Long},pdftitle={Motivic Lifts from One Fiber and Spin Motives for Hypersurfaces}}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\C}{\mathbb C}
\newcommand{\Gm}{\mathbb G_m}\newcommand{\PP}{\mathbb P}
\newcommand{\G}{\mathcal G}\newcommand{\N}{\mathcal N}
\newcommand{\SO}{\mathrm{SO}}\newcommand{\GS}{\mathrm{GSpin}}
\newcommand{\Spn}{\mathrm{Spin}}\newcommand{\Nm}{\mathrm{Nm}}
\newcommand{\End}{\operatorname{End}}\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Loc}{\mathrm{Loc}}\newcommand{\MLoc}{\mathrm{MLoc}}
\newcommand{\geo}{\mathrm{geo}}\newcommand{\topol}{\mathrm{top}}
\newcommand{\prim}{\mathrm{prim}}\newcommand{\one}{\mathbf1}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{thm}{Theorem}\newtheorem{lem}[thm]{Lemma}

\newtheorem{transfer}[thm]{Theorem}

\newcommand{\ci}{\textup{(CI)}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\HH}{\mathrm H}\newcommand{\DR}{\mathrm{dR}}
\newcommand{\Sym}{\operatorname{Sym}}\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\OO}{\mathcal O}\newcommand{\Bun}{\mathrm{Bun}}
\newcommand{\QC}{\mathrm{QCoh}}
\newcommand{\GL}{\mathrm{GL}}\newcommand{\rank}{\operatorname{rank}}
\newcommand{\T}{\mathcal T}\newcommand{\bb}{\mathcal B}
\newcommand{\ra}{\mathrm{Ran}}\newcommand{\dg}{\mathcal D}
\newcommand{\ac}{\mathcal A}\newcommand{\rr}{\mathcal R}
\newcommand{\lab}[1]{\par\smallskip\noindent\textbf{#1.}\enspace\ignorespaces}
\title{Motivic Lifts from One Fiber and Spin Motives for Hypersurfaces}
\author{Christopher D. Long}
\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give a proposed proof that the universal smooth hypersurface of degree $d\geq3$ and dimension $2r\geq2$ admits a $\mathrm{GSpin}$ lift in Nori motivic local systems after finite extensions of the number and coefficient fields and a finite \'etale cover of the parameter space. We prescribe the Clifford norm and determine the allowed Tate powers. We use primitive cohomology for odd $d$ and full middle cohomology for even $d$. The two half-spin objects specialize to Andr\'e motives. The argument combines a motivic lift at the Fermat point with a lift of geometric monodromy. A finite cover kills the characters measuring their failure to agree under conjugation. Using the proposed geometric-origin theorem for open curves in the companion paper, we extend a prescribed motivic lift at one fiber to a pointed finite \'etale cover of any smooth geometrically connected quasi-projective base after finite extensions. This transfer allows central kernels and infinite boundary monodromy. The hypersurface proof uses only the projective comparison.
\end{abstract}

\noindent
An $\ell$-adic representation occurring in cohomology at one prime does not by itself give a functor on the representation category of its structure group. For a spin lift the latter must recover the quadratic form, the norm, and all the Clifford multiplication maps in one category. We construct such a lift for a family, using a single fiber to supply its arithmetic part.

\begin{thm}[Universal hypersurface]\label{main}
Let $r\geq 1$ and $d\geq 3$. In the projective space of degree-$d$ equations on $\PP^{2r+1}$ let $U/\Q$ be the open parametrizing smooth hypersurfaces. For an integer $k$ write $\Q(-k)$ for the Tate object with first Hodge index $k$. Write $V$ for the twisted middle cohomology of the universal family, taking
\[
 V=\begin{cases}
 H^{2r}_{\prim}(r)&d\text{ odd},\\
 H^{2r}(r)&d\text{ even}.
 \end{cases}
\]
Choose a Betti frame at the Fermat equation, writing $W$ for the resulting quadratic space. After finite extensions of the ground and coefficient fields there is a geometrically connected finite \'etale cover of $U$ on which the pair $(V,\Q(-k))$ has a Nori motivic lift through
\[
 (\pi,\Nm):\GS(W)\longrightarrow\SO(W)\times\Gm
\]
exactly for the following parities of $k$.
\begin{equation}\label{eq:1}
 k\equiv\begin{cases}
 r(r+1)/2 & d\equiv0\pmod4,\\
 0 & d\equiv1,2\pmod4,\\
 r+1 & d\equiv3\pmod4
 \end{cases}\pmod 2.
\end{equation}
Here $\pi$ is the vector representation and $\Nm$ is the Clifford norm. The orientation is taken on the cover and $W$ is split over the enlarged coefficient field. At each closed point upstairs the two half-spin representations give pure Andr\'e motives. For fixed $r,d$ one cover and one pair of fields suffice for all allowed $k$.
\end{thm}

\noindent
Thus, over any number field, the degrees of the extensions required for individual equations are bounded in terms of $r,d$. The degree bound concerns the ground field. The coefficient field can be fixed in advance for the entire family. The assertion gives motivated tensors and makes no claim of algebraic cycle representatives.

\begin{transfer}[Quasi-projective one-fiber lifting]\label{general}
Let $F\subset\C$ and $E$ be number fields, $X/F$ smooth geometrically connected and quasi-projective, and $a\in X(F)$. Let $f:H'\to H$ be a surjection of connected reductive $E$-groups with central kernel. Fix a Nori motivic homomorphism $R:\G_X\to H$ with coefficients in $E$, in the notation of Section~1. Suppose that in one faithful representation its Betti local system is semisimple of geometric origin for every embedding $E\hookrightarrow\C$. Fix a motivic lift $A:\G_F\to H'$ of $R s_a$.

Using the open-curve criterion of \cite{GF}, there are finite extensions $F'/F$, $E'/E$, a geometrically connected finite \'etale cover $v:X'\to X_{F'}$ with $a'\in X'(F')$ over $a$, and a motivic lift $R':\G_{X'}\to H'_{E'}$ of the pullback of $R$ satisfying
\[
                   R's_{a'}=A|_{\G_{F'}}
\]
after coefficient extension. No finiteness hypothesis is imposed at infinity.
\end{transfer}

\noindent
The proof is in Section~3. We use only the curve case of the endomorphism criterion in \cite{GF}, with its dense-open convention. That proposed theorem uses a moving Hecke comparison with full frames. It does not use the transfer proved here. Theorem~\ref{main} and the finite-boundary argument below have a separate proof using projective curves. Theorem~\ref{general} transports a specified motivic lift. It gives no criterion for producing one at an isolated point.

\lab{Relation to previous work}
Long \cite{Q,L} proposed the quintic realization and the central-isogeny argument, including the parity calculation and a fixed-prime realization by deformation. We use geometric origin in the sense of \cite[Definition 2.9]{LS}. For each simple constituent on the base we require its restriction to some dense open to occur in the cohomology of a smooth projective family there. Different witness degrees can be made equal. For a common larger degree $n$, multiply a degree-$i$ witness by a fixed product of $n-i$ elliptic curves. Its degree $n-i$ cohomology contains a nonzero constant subspace. K\"unneth and disjoint unions, with repetitions, give one witness including all multiplicities. We use tensor closure and generically surjective descent as in \cite[Proposition 2.10]{LS}. The additional assertion here is the group-valued lift on one cover, with the same motivic tensors for all realizations. Forgetting the norm gives a potential case of the central-torus problem of Patrikis \cite[Conjecture 4.3.1]{P}. Prescribing the norm instead gives a finite kernel $\mu_2$ and an integrality obstruction. We allow a finite extension of the ground field. We make no assertion of descent to the initial field. Related work includes the rigid constructions of Patrikis \cite{PM}, spin-valued examples of Tang \cite{T} and the moving Hecke extraction for rigid systems of F{\ae}rgeman \cite[\S5.2]{F}. Our priority claim concerns simultaneous motivic lifting with prescribed norm over the parameter space. Neither the parity calculation nor the projective geometric-origin implication is claimed here for the first time. The averaging operation has precedents in \cite[\S3]{FN}.

\lab{Geometric step \ci}
On a smooth projective complex curve, an existing lift through a central isogeny of connected reductive groups is geometric in every representation if the projected system is semisimple of geometric origin in a faithful representation. This is the curve case of \cite[Theorem 5]{L}. We give a revised proof in Sections 7--12. It uses the unramified de Rham equivalence \cite{GR,II}. In particular it needs no assertion about local systems with arbitrary boundary monodromy.

\lab{Structure of the argument}
Lemma~\ref{glue} glues two homomorphisms and Lemma~\ref{test} passes from complex witnesses to a rational representation of the geometric kernel. Theorem~\ref{curve} combines these lemmas with \ci. Sections 4--5 prove Theorem~\ref{main}. Section 6 compares the Hodge and Galois groups. In the proof of \ci, Section 7.1 spells out the graph recovery of \cite[\S11.1.5]{II}, and Sections 8--10 identify the moving coefficient up to a finite line. The stronger bound on its order in Sections 10.3--10.4 is independent of the application. Section 11 selects a specified lift and Section 12 deduces the projective theorem.
\section{Gluing two lifts}
For a smooth geometrically connected quasi-projective variety $X$ over a number field $F\subset\C$ with $a\in X(F)$, use the Betti fiber at $a$ and the split exact sequence of Jacobsen and Jacobsen--Terenzi \cite{J,JT}
\begin{equation}\label{eq:2}
 1\longrightarrow \N_X\longrightarrow\G_X
  \xrightarrow{\ p_X\ }\G_F\longrightarrow 1,\qquad s_a:\G_F\longrightarrow\G_X.
\end{equation}
Here $\G_F$ is the Nori motivic Galois group of the field and $\G_X$ is dual to $\MLoc(X)$. The kernel is dual to the full category $\Loc^N_{\geo}(X)$ of rational Betti subquotients of motivic local systems. In particular $\pi_1^{\topol}(X(\C),a)$ is Zariski dense in $\N_X$. The density follows by Tannaka duality since this full tensor subcategory of local systems is closed under subquotients. It persists after scalar extension. Formula \eqref{eq:2} is functorial for pointed pullbacks. We extend coefficients to a number field $E$ and suppress this in group notation. A motivic lift means a homomorphism of affine group schemes over $E$ above the prescribed homomorphism, or equivalently a tensor functor with the indicated identification of Betti fibers. We work with linear algebraic target groups over $E$.

\begin{lem}[Finite character correction]\label{glue}
Let $f:H'\to H$ be a central isogeny with kernel $Z$ of exponent $e$, and let $R:\G_X\to H$. Suppose we have homomorphisms
\[
 b:\N_X\to H',\qquad A:\G_F\to H',\qquad
 fb=R|_{\N_X},\qquad fA=R s_a.
\]
On a pointed finite \'etale cover, $R$ lifts with the prescribed restrictions pulled back. The cover can be taken of degree $|H_1(X(\C),\Z/e)|$.
\end{lem}
\begin{proof}
For a point $q$ of $\G_F$ over any algebraically closed overfield of $E$, write $\alpha_q(n)=s_a(q)n s_a(q)^{-1}$. The two homomorphisms in $n$ below agree modulo $Z$, so centrality makes their ratio a character
\begin{equation}\label{eq:3}
 c_q(n)= b(\alpha_q(n))\big(A(q)b(n)A(q)^{-1}\big)^{-1}\in Z.
\end{equation}
Its restriction to the topological group factors through $H_1(X(\C),\Z/e)$. Take the connected cover pointed above $a$ corresponding to the kernel of this homology map. It is algebraic by Riemann existence and invariance of geometric \'etale fundamental groups under algebraically closed extensions in characteristic zero \cite[Expos\'es X, XII and XIII]{SGA}. The corresponding subgroup of the geometric profinite group is characteristic, being the kernel of its maximal abelian exponent-$e$ quotient. In the arithmetic fundamental group take the semidirect product of this kernel with the section at $a$. It has the specified index and gives a geometrically connected pointed cover over $F$.

For the cover $Y\to X$ let $i:\N_Y\to\N_X$ be its map. Density gives $c_q i=1$. This test is schematic since affine group schemes in characteristic zero are reduced, and we allow arbitrary algebraically closed overfields. Now
\[
 \G_Y=\N_Y\rtimes\G_F\longrightarrow H',\qquad
 (n,q)\longmapsto b(i(n))A(q)
\]
is a homomorphism by \eqref{eq:3} and functoriality. It lifts the given system. In particular we only require $b(i(\alpha^Y_q n))=A(q)b(i(n))A(q)^{-1}$, where $\alpha^Y$ is conjugation by the new section. We do not require that $\N_Y$ embed in $\N_X$ or coincide with the kernel of the homology quotient there. The characteristic property is used for descent of the cover.
\end{proof}

\noindent
In particular the argument needs no connectedness conjecture for $\G_F$. It does require a genuine motivic lift at the point. Occurrence of a spin constituent in one $\ell$-adic cohomology group alone does not give $A$.

\lab{Why the cover matters} Even if a lift on the geometric group exists, it can be moved by the action of the point group. For instance, let the geometric group be $(\Z/2)^2$ and let the other factor interchange the coordinates. A lift of the trivial character through squaring on $\Gm$ can be the sign on the first coordinate. It cannot extend to a character of the semidirect product, since conjugation exchanges the two signs.

\section{From a complex witness to the kernel}
The following version of the moving-curve argument of \cite[Lemma 6]{L} keeps the ground field algebraic. It also works for punctured curves. All algebraic data in the hypotheses are over $\overline{\Q}$ and may be defined over finite extensions of $F$.

\begin{lem}[Test by a family with a section]\label{test}
Let $D$ be a rational Betti local system on $X$. Suppose a smooth family $q:Y\to B$ of connected curves over a smooth integral base has a section $s$ and a dominant map $u:Y\to X$ with $us=a$. Assume that generically the family has a smooth proper compactification with finitely many deleted sections, allowing a generically finite change of base. If $(u^*D)_\C$ on a fiber generic over $\overline{\Q}$ is semisimple of geometric origin, then $D\in\Loc^N_{\geo}(X)$.
\end{lem}
\begin{proof}
Make the base change at the generic fiber and spread out. Choose smooth projective witnesses for all the simple types on the selected complex fiber. Use a common open and delete the marked point too. Spread the witnesses, including the additional punctures, over a smooth integral $T$ dominant over $B$. Concretely, adjoin the finitely many coefficients to the coordinate algebra of an affine open of $B$ inside $\C$, localize for smoothness, disjoint sections and smooth projectivity over their complement, then base change to $\C$. The chosen point remains because it comes from the embedding of this algebra into $\C$. Smoothness of $T$ and integrality after complex base change follow by shrinking over the algebraically closed field $\overline{\Q}$. The algebraic model uses only finitely many elements of $\overline{\Q}$. No intertwining matrix is spread.

Write $j:Y^\circ_T\hookrightarrow Y_T$ for the additional deletions, $H$ for the sum of rational cohomology witnesses and $D'=(u^*D)|_{Y^\circ_T}$. Inside $\Pi=\pi_1(Y^\circ_T)$ let $N$ be the image of the chosen punctured fiber group. Local topological triviality with marked sections gives $\Pi/N=\pi_1(T)$. By Deligne semisimplicity for $H$ on the fiber there are maps
\begin{equation}\label{eq:4}
 H\otimes q^*P\twoheadrightarrow D',\qquad
 P=\Hom_N(H,D'),\qquad q^*P\hookrightarrow H^\vee\otimes D'.
\end{equation}
Indeed evaluation is onto over $\C$ by occurrence of every simple target type, regardless of multiplicities. Intertwiners commute with scalar extension by finite dimensionality (a finite subsystem of the linear equations suffices), so this holds over $\Q$. Conjugation gives the indicated base action.

Apply ordinary $s^*j_*$ to the injection. Left exactness and the constant value at the section give
\begin{equation}\label{eq:5}
 P\hookrightarrow (s^*j_*H^\vee)\otimes\underline{D_a}.
\end{equation}
Indeed $j_*q^*P=q^*P$ across the deleted sections by local connectedness of a punctured disk. The coefficient is degree zero of $s^*Rj_*H^\vee$. Here $j_*$ in \eqref{eq:5} means ordinary sheaf direct image. Inverse image is exact on these analytic sheaves, and tensoring with the extended system commutes with $j_*$ by local triviality. The factor $D_a$ is used only as a rational vector space. After shrinking $T$ this coefficient underlies a Nori motivic local system by the six operations and generic lissity. Indeed, take perverse cohomology in degree $\dim T$ of the complex with unshifted Betti realization. Where all cohomologies are lisse this gives ordinary degree zero shifted by $\dim T$. We may now lose the selected point since \eqref{eq:4} is already defined.

By \eqref{eq:4}--\eqref{eq:5}, $D'$ is a Betti subquotient of a motivic local system. Take a closed point in the generic fiber of $Y_T^\circ\to X$ over $\overline{\Q}(X)$. Its closure becomes finite \'etale over a dense open $W\subset X$ after shrinking. Restriction, finite direct image and trace give the same subquotient assertion for $D|_W$. For the resulting finite cover $v$, the unit $D\to v_*v^*D$ splits by trace divided by the degree. The functor $v_*$ is exact on local systems and carries the ambient motivic realization to another such realization.

For $h:W\hookrightarrow X$ apply perverse middle extension to the shifted local systems. It preserves injections and surjections separately by its image definition and the one-sided exactness of the two direct images. A monomorphism is tested inside the perverse direct image and an epimorphism on the quotient of the perverse extension by zero. Full exactness of middle extension is unnecessary. Thus $D[\dim X]$ is a subquotient of the realization of a perverse motive. By \cite[Corollary 5.15, Remark 5.16]{JT}, $D$ belongs to $\Loc^N_{\geo}(X)$. All auxiliary data descend to a finite extension of $F$, immaterial by \cite[Lemma 2.17]{JT}.
\end{proof}

\section{Motivic transfer from a pointed base}
\subsection{The projective comparison and finite boundary}
\begin{thm}[One fiber]\label{curve}
Let $X/F$ be a smooth geometrically connected curve with $a\in X(F)$. Let $f:H'\to H$ be a surjection of connected reductive groups with central kernel. Let $R:\G_X\to H$ be motivic. In a faithful representation, at all coefficient embeddings, assume its Betti monodromy is semisimple of geometric origin with finite local monodromy at the missing points. If $R s_a$ admits a motivic lift, then after finite field and coefficient extensions and a pointed finite \'etale cover the entire system admits a motivic lift extending that at $a$.
\end{thm}
\begin{proof}
First take a finite kernel. A Betti lift exists after a finite cover. Indeed the inverse image in $H'(\overline{\Q})$ of the finitely generated Betti image is a finitely generated linear group, being a finite extension. By Mal'cev's residual finiteness theorem \cite{Mal} take a finite-index subgroup missing every nonidentity kernel element. It maps isomorphically to its image, providing the required lift after pullback. Its generators use just a finite coefficient extension. These covers descend with their marked points after finite ground extension.

Peripheral images upstairs are finite by finiteness of the kernel. For all the punctures and coefficient embeddings, kill their nonidentity elements by further finite-index normal subgroups using residual finiteness. The new systems extend to the smooth projective completion. Their fundamental group representations factor through the quotient by the normal closure of these peripheral loops. Geometric origin downstairs is tested on an open, and semisimplicity survives finite-index restriction. Indeed the subgroup closure has the same identity component as the original closure and the component group is finite in characteristic zero. All downstairs labels are available by tensor generation inside the reductive image closure. Apply \ci\ there. The lifted systems are semisimple since the identity component of the image closure maps finitely onto its downstairs counterpart, semisimple by \cite[4.2.9(a)]{Del}. In particular its connected solvable radical is trivial.

On the resulting curve $X'$ take the underlying rational Betti system of a faithful upstairs representation, by restriction of scalars. Its complexification collects all coefficient conjugates. Lemma~\ref{test} with base a point and identity evaluation applies. The $E$-action commutes with the kernel by density of the topological group. The centralizer of this action on the rational space is the restriction of scalars of the $E$-linear general linear group. Adjunction for restriction of scalars therefore recovers the representation over $E$. Here $E$ includes the finite extension used to define the lift. Hence we obtain $b:\N_{X'}\to H'$ as required in Lemma~\ref{glue}. Indeed the defining equations of the closed subgroup and $fb=R|_{\N_{X'}}$ hold on the dense image. Apply that lemma.

In general choose, after splitting tori, a quotient $t:H'\to T$ of its abelianization inducing an isogeny on $(\ker f)^\circ$. This is possible because the derived group meets that central torus in a finite group. Choose characters forming a rational basis on its image. Then $(f,t):H'\to H\times T$ has finite central kernel and is onto by dimension. Add the constant parameter $tA p_X$ to $R$, where $A$ is the given lift at $a$, and use the finite case.
\end{proof}

\lab{Specializing} At any closed point where the downstairs representation factors through the pure motivic group, a finite-kernel lift does too. The kernel of the projection to the pure group acts trivially on all weight gradeds by \cite[Theorem 10.2.5]{HMS}. It is therefore pro-unipotent and maps trivially into a finite group in characteristic zero. The pure category at a point identifies with Andr\'e motives by \cite[Theorems 10.2.7--8]{HMS}. This uses no equivalence between relative pure categories.

\lab{Degree on a complete curve} If $f$ is an isogeny with kernel of exponent $e$ and $X$ has genus $g\ge1$, the Betti lifting obstruction in $H^2(\pi_1(X),Z)$ evaluates in $Z$ on the fundamental class. Pullback by a cyclic cover of degree $e$ kills it. The genus becomes $g'=1+e(g-1)$. The next cover in Lemma~\ref{glue} has degree $e^{2g'}$, giving the geometric degree bound $e^{1+2g'}$. The first cover is unnecessary for a specified Betti lift. In genus zero the geometric group is trivial.

\lab{Applicability}
For smooth projective $X$ of any dimension the same proof of Theorem~\ref{curve} works using Theorem~\ref{central} directly. After the Betti lifting cover, use the section argument with a general complete-intersection family as in Section 12 to obtain the rational kernel representation. The explicit cyclic degree estimate is specific to curves.

\subsection{Quasi-projective bases and arbitrary boundary}
\begin{proof}[Proof of Theorem~\ref{general}]
We isolate the open-curve input in the third step. We may enlarge both fields finitely throughout. Restriction on the point group and pullback of $R$ are always taken together, using the compatible Betti fiber at the chosen point.

\lab{1. Fixing the torus parameter}
Put $Z=\ker f$ and $D=Z^\circ$. After a finite coefficient extension, split the relevant tori. The map $D\to H'_{\rm ab}$ has finite kernel because the derived group has finite center. Choose $\dim D$ integral characters of $H'_{\rm ab}$ whose restrictions are a rational basis of the character space of $D$. They give a map $t:H'\to T$ to a split torus for which $t|_D$ is an isogeny. Then
\[
 f_1=(f,t):H'\longrightarrow H\times T,\qquad
 R_1=(R,tA p_X)
\]
give a finite central kernel and the specified lift $A$ at $a$. Indeed the kernel is finite and the closed image has full dimension in a connected group. The geometric system of the added torus is constant, so the hypothesis on all embeddings persists in the direct sum of faithful representations. Retain $f_1,R_1$ for the rest of the proof. This reduction does not assert geometric origin for an arbitrary lift through a torus.

\lab{2. One Betti lift over a number field}
Let $\Gamma$ be the image of the topological fundamental group under $R_1$, using coefficients in the current field $E$. It is finitely generated since a complex quasi-projective variety has finite CW type. The inverse image $\widetilde\Gamma$ in $H'(\overline{\Q})$ is a finite extension of $\Gamma$. By residual finiteness \cite{Mal}, intersect finitely many finite-index normal subgroups, each omitting a different nonidentity element of $\ker f_1$. The result maps isomorphically to a finite-index subgroup $\Gamma_0\subset\Gamma$. Take the preimage of $\Gamma_0$ under the monodromy map. It defines a connected pointed finite cover $X_0$ with a lift $\rho'$ given by this inverse. Riemann existence and invariance under algebraically closed extensions in characteristic zero \cite{SGA} realize the cover over $\overline{\Q}$. Descend it and a chosen point $a_0$ over $a$ to a finite extension of $F$. Its geometric connectedness follows from the original complex cover. A finite generating set of the lifted group uses a single finite extension of $E$. Thus the conjugates used below come from one representation, not independently chosen lifts.

\lab{3. The only use of the companion theorem}
We may suppose $\dim X>0$, the zero-dimensional case being the given point. For a curve use the identity family on $X_0$. In higher dimension take a smooth projective compactification of $X_0$ with simple normal crossings boundary over $\overline{\Q}$. Use general complete intersections of $\dim X-1$ sufficiently ample divisors through $a_0$. To see dominance, blow up $a_0$ and take general members of the very ample system $kL-E_{a_0}$ for large $k$, with $L$ the pullback of an ample divisor. The universal incidence off the exceptional divisor is a product of projective bundles over that open. Restriction to a nonempty open of good parameters still has dominant evaluation. Bertini gives smooth connected curves meeting the exceptional divisor transversely in one point, since its restricted linear system is linear. This yields the section. They meet the boundary transversely away from its crossings. After shrinking the parameter and a finite change splitting the finite \'etale boundary, these data satisfy Lemma~\ref{test}. On the blowup use the blowdown for evaluation. The distinguished section evaluates to $a_0$.

On a complex fiber generic over $\overline{\Q}$ the downstairs witnesses restrict on dense opens. In fact the evaluation is dominant and there are only finitely many embeddings. If the opens of the witnesses are defined using transcendental coefficients, choose the parameter generic also over a countable algebraically closed field containing these coefficients. For each witness the inverse image of its open in the total family is dense by dominance. Its projection contains a nonempty open of parameters, so the generic fiber meets it. The family itself remains defined over $\overline{\Q}$, as required for the spreading in Lemma~\ref{test}. On the selected curve the restricted downstairs representation is semisimple by Deligne semisimplicity for the restricted smooth projective witnesses and surjectivity of the fundamental group of a punctured curve onto that of the curve. Its image closure is reductive.

For each embedding and each irreducible algebraic label $V$ upstairs the restricted lift is semisimple in $V$, since the unipotent radical of its image closure maps trivially downstairs and the kernel is finite. With $e$ the exponent of $\ker f_1$, both $\End V$ and $(\det V)^e$ descend to $H\times T$ by the scalar action of the kernel. Hence their systems are geometric by tensor generation, and the second has finite monodromy by \cite[Corollary 4.2.9(a)]{Del}. The determinant itself has finite order. Apply the curve case of \cite{GF} to $V\rho'$ on this curve. Equivalently this is the central-isogeny consequence at the end of its section on quasi-projective varieties. All the upstairs labels are therefore geometric on the test fiber. This argument never fills a puncture carrying infinite inertia.

\lab{4. Coefficients and gluing}
Choose a faithful $E$-representation $U$ of $H'$ over the enlarged field. For $D_0=\operatorname{Res}_{E/\Q}(U\rho')$, the complexification is the sum over every embedding of the coefficient field. Each summand on the test fiber satisfies the preceding conclusion, after splitting its label into irreducibles. Lemma~\ref{test} gives a rational representation of $\N_{X_0}$ whose restriction to the topological group is exactly $D_0$, after identifying Betti fibers. The $E$-action on this rational space commutes with the representation by density. Restriction of scalars adjunction now gives an $E$-linear representation. The defining equations of $H'$ in $\GL(U)$ and the equation $f_1 b=R_1|_{\N_{X_0}}$ hold on the same dense topological image, hence give the required $b:\N_{X_0}\to H'$ over $E$.

Apply Lemma~\ref{glue} to $X_0,a_0,b,A$. Its single homology cover kills the conjugation errors for every point of the arithmetic group. The resulting homomorphism sends the new section to $A$ by its formula at $n=1$. Projecting the prescribed quotient from $H\times T$ to $H$ gives the assertion. The final correction has degree $|H_1(X_0(\C),\Z/e)|$. This does not bound the index used in step 2.
\end{proof}

\lab{A test of the coefficient hypothesis}
A complex constituent by itself does not recover the rational Betti system needed in step 4. For instance a generator acting on $\Q(\sqrt2)$ by multiplication by $1+\sqrt2$ has two different conjugate eigenvalues. A single eigenspace is not a rational subspace even though the total representation is rational. We use no descent of a selected complex projector.

\lab{Scope and dependence}
The original conditional argument in \cite[\S3]{MLfirst} used the trivial-determinant tensor question. The proof above uses the endomorphism criterion directly, which avoids a component-killing cover on each test curve. The added conclusion is a consequence of that argument and \cite{GF}. A finite cover can leave infinite inertia: a unipotent block $\exp N$ with $N\ne0$ has $\exp(mN)\ne1$ for every positive $m$. The remaining hypotheses, including the motivic lift at one point and the geometric-origin assumption for all conjugates, are unchanged. The result allows a ground extension, and does not settle the general lifting problem of \cite{P}.

\section{A motivic lift at the Fermat point}
\noindent
Take $m=2r+2$, $K=\Q(\zeta_d)$, and set $\nu=\Q(-k)$. We work at first over $\overline{\Q}$ with $K$-coefficients. All objects and maps constructed below descend to some number field. The motive of the Fermat hypersurface is of abelian type by the Shioda--Katsura construction \cite[Theorem I]{SK}, as recalled in \cite[\S5.3]{FV}. In dimension $j\geq 2$ a blowup of the product of the Fermat varieties of dimensions $j-1$ and $1$ maps generically finitely onto it. The center is a product in dimensions $j-2$ and zero. Trace and the blowup formula reduce the claim to curves and points.

\lab{Diagonal projectors} As in \cite[\S6]{L}, the primitive summands are indexed by
\[
 1\le b_i<d,\quad \sum_{i=1}^m b_i=jd .
\]
The group $\mu_d^m/\mu_d$ acts by algebraic correspondences. The sum condition makes each tuple a character of this quotient. We retain all tuples separately. In the Jacobian ring the monomial $\prod x_i^{b_i-1}$ has degree $jd-m$, and the volume form contributes one to each exponent. The residue description \cite{Gr} thus gives a single line for each projector over $K$. The first Hodge indices after twisting are $m/2-j$ at the chosen embedding. Other embeddings permute the labels. Here in Section 4 the base embedding is fixed and the embeddings being varied are those of the coefficient field $K$. Multiplication of the exponents by a unit modulo $d$ still selects one member of each nonsingleton inverse pair. The conjugate selects the opposite members. Inverse labels pair perfectly. In even degree the unique self-inverse label has every entry $d/2$. Its type is $(0,0)$ at every embedding, hence it is the unit by Andr\'e's fullness theorem on abelian motives \cite{A}. Together with the hyperplane-power line it gives a split plane after enlarging coefficients. For the non-self-inverse pairs choose one line from each, with sum $L_0$. Thus $V_a=L\oplus L^\vee$ with $L=L_0$ or $L=L_0\oplus\one$. In particular $\det V_a$ is trivial motivically.

\lab{The square root} On the split Levi $\mathrm{GL}(L)$, the exterior algebra action on $\Lambda^\bullet L$ lifts $g\oplus(g^{-1})^\vee$ with norm $\det g$. Conjugation transports exterior multiplication and contraction by these two actions. For a diagonal entry $t$, put $P_i=(e_i\wedge-)\circ\iota_{e_i^\vee}$. Then $P_i^2=P_i$ and reversal takes $P_i$ to $1-P_i$. Thus $1+(t-1)P_i$ has norm $t$. Multiplying the commuting factors gives the determinant on the diagonal torus. The exterior action preserves the grading and normalizes the vector space of Clifford generators. It belongs to the even Clifford units and the two characters agree everywhere by conjugacy and density. A central scalar multiplies the norm by its square. It suffices to find a motivic line $M$ with
\begin{equation}\label{eq:6}
 M^{\otimes 2}\simeq \nu\otimes(\det L_0)^{-1}.
\end{equation}
Let $p_\sigma$ be the first Hodge index of $\det L_0$ at $\sigma:K\hookrightarrow\C$. We have $p_{\bar\sigma}=-p_\sigma$. Modulo two each $p_\sigma$ equals
\begin{equation}\label{eq:7}
 B=\sum_{i>0} i\,h^{r+i,r-i}_{\prim}
   \equiv \frac12\sum_{b}\left(\frac m2-\frac{\sum b_i}{d}\right)^2\pmod 2.
\end{equation}
Indeed each inverse pair contributes up to a sign, and $w^2\equiv w\bmod 2$ for integral $w$. The sum is over the indicated tuples. We compute its parity below.

For $k\equiv B\bmod 2$, the integers $n_\sigma=(k-p_\sigma)/2$ have conjugate sum $k$. These are the first indices of a weight-$k$ line with $K$-coefficients in abelian motives. To see this, subtract $k$ times the indicator of one CM type. Every remaining antisymmetric function is an integral combination of differences of CM types differing at just one conjugate pair.

Realize each type by $H^1$ of a CM abelian variety over $\overline{\Q}$ with its $K$-action \cite{M}, using duals and tensor products over $K$. The two sides of \eqref{eq:6} then have isomorphic $K$-Hodge structures. Fullness \cite[Theorem 0.6.2]{A} on the underlying rational abelian motives makes this isomorphism motivated. It commutes with $K$ by faithfulness of Betti realization. This solves \eqref{eq:6} over $K$ before enlarging the coefficient field to split the extra plane. Motivated cycles over $\C$ on varieties over $\overline{\Q}$ descend here by spreading the finite auxiliary data to a smooth connected base and specializing at an algebraic point. The operations defining them commute with transport, and the target cohomology is constant. All these data use a finite extension. The lift acts on $M\otimes\Lambda^\bullet L$, with the two parities giving the two half-spin objects. Precompose the resulting homomorphism on the pure motivic group with the quotient from $\G_F$ to obtain the required $A$ in \eqref{eq:3}.

\lab{Parity independently of choices}
Use the Griffiths residue description \cite{Gr}. With $m=2r+2$ let $f,g,h$ be the sums of $z^i,(i-d/2)z^i,(i-d/2)^2z^i$ respectively for $1\le i<d$. The half second moment in \eqref{eq:7} is
\[
 A=\frac{1}{2d^3}\sum_{\zeta^d=1}(mh f^{m-1}+m(m-1)g^2 f^{m-2})(\zeta)
 =\frac{m(d-1)(d-2)}{24d^2}\big((d-1)^{m-1}+1-(m-1)d\big).
\]
Indeed $f=-1$ away from $1$ on this set, $g(1)=0$, $h(1)=d(d-1)(d-2)/12$, $\sum h=0$ and $\sum g^2=-dh(1)$. Opposite tuples make the half sum integral and give $A\equiv B\bmod2$. For odd $d$ the bracket is $1-(2r+1)d$ modulo four. For $d\equiv1$ modulo four the factor $d-1$ forces even parity together with $m$ and the even bracket. For $d\equiv3$ the parity is odd exactly for even $r$. For even $d$ the quotient $Q$ of the bracket by $d^2$ is integral and congruent to $-r(2r+1)$ modulo $d$ by binomial expansion. Now $A=(r+1)(d-1)(d-2)Q/12$. If $d\equiv2$ modulo four, $4\mid d-2$ and $(r+1)Q$ is even. If $4\mid d$, $d-2$ has valuation one and $(r+1)Q\equiv-r(r+1)(2r+1)$ modulo four. This gives \eqref{eq:1}.

\lab{Example}
For a quartic surface one obtains $A=1$ and $k$ odd. For a quintic surface the four positive weights are all one, so $A=4$ and $k$ is even. For a sextic fourfold $A=430$ and the full twisted middle group has rank $2606$. Its primitive part has odd rank, and the extra fixed line is used only to express the lift in the even-dimensional Clifford model.

\section{One cover for the universal family}
\begin{proof}[Proof of Theorem~\ref{main}]
Fix $k$ of the allowed parity and write $\nu=\Q(-k)$. The universal smooth projective family gives a Nori motivic local system by relative cohomology. Its form comes from cup product and trace, and the primitive projection uses the hyperplane class. Take a connected finite \'etale cover killing the geometric determinant. At the chosen point above Fermat the determinant is motivically trivial by Section 4. Exactness and splitting in \eqref{eq:2} therefore give a motivic orientation on this cover. Take a further connected finite \'etale cover $X$ admitting a Betti lift of $(V,\nu)$ by the finite-index argument of Theorem~\ref{curve}. Select a point $a'$ above Fermat. Enlarge the fields to define the covers, point and coefficients.

\lab{Pencils} In the projective space of equations take the open $B$ of directions of lines through Fermat meeting the discriminant transversely in its one-node locus. It is nonempty. The marked singular-point incidence is a projective bundle of dimension one less than the parameter space. Two distinct singularities impose independent first jets for $d\geq3$, and degeneracy of the Hessian is a proper extra condition at a single marked point. This puts the exceptional image in codimension at least two. At a node the critical value has nonzero differential given by evaluation. Projection of the discriminant from Fermat is finite and generically \'etale. These are the pencil calculations of \cite[\S6]{L}.

In coordinates at the two points $[1:0:\cdots]$ and $[0:1:\cdots]$ the two sets of first-jet monomials $x_i^{d-1}x_j$, $i=0,1$, are disjoint for $d\ge3$. The Hessian at a single prescribed singularity varies freely via $x_0^{d-2}x_jx_k$, $j,k>0$. Thus the incidence dimension argument includes cubics. A line through the smooth Fermat equation cannot be contained in the discriminant, so the projective projection restricted to it is quasi-finite and hence finite. A general pencil after pullback to a connected cover can have punctures with nontrivial ramification on completion. Only the inertia in the lifted representation is killed on an auxiliary cover of that curve. The auxiliary cover never needs to extend across the parameter space.

The incidence of punctured lines over $B$ is a topological fiber bundle with a section at Fermat. Evaluation to $U$ is an isomorphism over a dense open, hence surjects on fundamental groups by general position. Since the section maps to a point, the fiber group already surjects on $\pi_1(U)$. After pulling back $X\to U$ the curves stay connected because the fiber subgroup acts transitively on the sheets, and the new section above Fermat maps to $a'$. Evaluation is dominant. The generic curve has a smooth projective completion, and after a finite extension of $\overline{\Q}(B)$ the punctures are rational. Spreading out gives the compactification required in Lemma~\ref{test}.

\lab{Using only projective curves} Transversality gives a smooth total space near the node. A puncture acts by a reflection by Picard--Lefschetz in even dimension \cite{PL}. Upstairs it still has finite image in the lifted group. On each selected curve kill that inertia by a further finite \'etale cover of the punctured curve and fill in, as in Theorem~\ref{curve}. On the completion apply \ci\ to the given lift. Finite direct image and trace descend geometric origin on a dense open of the punctured curve. This argument uses no global finite-inertia assertion at exceptional divisors over the discriminant.

Apply Lemma~\ref{test} on $X$ to the underlying rational system of a faithful representation of the lift, including all coefficient conjugates. As in Theorem~\ref{curve} this supplies $b$. Section 4 supplies $A$ with the stated norm. Lemma~\ref{glue} now gives one motivic lift on a finite \'etale cover, and specialization gives Andr\'e motives. For even $d$ the vector representation fixes the hyperplane-power line pointwise. Its stabilizer pulls back to $\GS(V_{\prim})$ because the even Clifford algebra of the complement supplies lifts and contains the scalar kernel. Either half-spin module restricts to the odd-dimensional spin representation.

\lab{Necessity and uniformity}
For a Hodge cocharacter the vector weights at a point occur in pairs $\pm w_i$. The spin weights of a lift of norm $\Q(-k)$ are
\[
 \frac{k+\sum_i \epsilon_i w_i}{2},\qquad \epsilon_i\in\{1,-1\},
\]
using the convention that $\Q(-1)$ has first index $1$. Indeed over the scalar extension splitting a maximal torus, orient one direction in each weight pair. The exterior model gives the sums of subsets of the $w_i$, translated by $(k-\sum_i w_i)/2$ to impose the norm. Their integrality requires $k\equiv B\bmod 2$ by \eqref{eq:7}, even after further base change. The Hodge numbers are constant in the smooth family, giving necessity at every fiber. A central Tate twist by $\Q(-t)$ changes $k$ to $k+2t$. The twist is defined over the same fields and the same cover, so this proves the remaining assertions about the norm. For a cover of degree $D$ defined over $F_0$, any equation over $F$ acquires a point upstairs after an extension of $F$ of degree at most $D[F_0:\Q]$, by taking a closed point of the fiber over $FF_0$. This bound is existential.
\end{proof}

\lab{A shorter pointwise argument} For a given equation, choose a smooth intermediate equation lying on good pencils both through it and through Fermat. The two opens of choices intersect and have an algebraic point over a finite extension. After killing the geometric determinant, apply Theorem~\ref{curve} on the smooth locus of the first pencil. A point over the intermediate equation supplies the motivic input for the second pencil. This bypasses the moving family of lines, at the cost of the uniform assertion.

\section{Hodge and Tate tensors}
\lab{A Hodge and Tate consequence}
Write $S=S^+\oplus S^-$ for the full spin motive of a closed fiber upstairs. The action of the split Clifford algebra and its symbol decomposition give motivated isomorphisms
\[
 \End_E(S)\simeq\mathrm{Cl}_E(V)\simeq\bigoplus_{j=0}^{\dim V}\Lambda^j V
\]
as objects over the common coefficient field $E$. The first is an algebra isomorphism and the second uses antisymmetrization in characteristic zero. In particular $V$ is a motivated summand of $\End(S)$. Its inclusion defines a Hodge tensor and Galois-invariant tensors at each prime in the realizations of this motive. We infer neither algebraic correspondences nor independence of Frobenius polynomials from the prime. Even in the quintic surface example, $V$ has rank $52$ and Hodge indices $1,0,-1$ with multiplicities $4,44,4$. The norm can be the unit object ($k=0$), and each half-spin motive has rank $2^{25}$. The construction does not identify these objects with first cohomology of abelian varieties.

\lab{The two realizations} The cup product, Tate norm and primitive projector are maps of motives. Hence the lift gives a homomorphism into the split Clifford group after choosing a Betti frame, with one common coefficient field. Composing with realization gives the corresponding tensor identities without choosing new summands prime by prime. Taking the group of the full spin representation avoids the possible central kernel of either half separately. In the quintic case the first indices in the full spin module are $-2,-1,0,1,2$ at $k=0$.

\lab{Mumford--Tate equivalence} For each prime $\ell$ the connected Mumford--Tate conjecture for the full spin object $S$ is equivalent to that for $V$. Use underlying rational objects. We use the full Mumford--Tate group, including homotheties when the weight is nonzero. Both it and connected $\ell$-adic monodromy lie, after comparison, in the restriction of scalars of $\GS$. Indeed both come from the same tensor functor. The full spin representation is faithful. The finite map $(\pi,\Nm)$ projects the two groups onto the corresponding groups of $(V,\nu)$ by functoriality. A connected subgroup with given image under a finite homomorphism equals the identity component of the preimage, by dimension. Thus equality is equivalent upstairs and downstairs.

If $k=0$ there is nothing to add to $V$. Otherwise adjoining $\nu$ adds an independent $\Gm$ on the Hodge side by the weight cocharacter. On the Galois side pass to a field of connected monodromy. A proper subgroup surjecting to both factors would give a nonzero power of $\nu$ equal to a character of the group of $V$, by quotienting out the finite kernel over that group. At good Frobenius elements every such character has absolute value one by weight zero, since over $\overline{\Q}_\ell$ it occurs as a subquotient of a finite sum of tensor words in $V,V^\vee$. A nonzero power of $\nu$ fails this test.

\section{Recovering the moving Hecke action}
We now prove the simple-group assertion needed for \ci. The key issue in applying \cite{L} is to identify the normalized operation as a family. We reconstruct the comparison independently from the Ran action. All categorical tensor products below are derived. Use $\omega_C$ for the canonical line of the curve. Fix a smooth projective complex curve $C$, a simple simply connected group $G$ and its adjoint dual $H$. Put
\[
 Z=\mathrm{LocSys}_{G,\DR}(C),\quad\rr=\QC(Z),\quad
 \ac=\mathrm{DMod}_{1/2}(\Bun_H(C)),\quad\dg=\mathrm{DMod}(C).
\]
Use the derived spectral stack. Fix $\kappa^2=\omega_C$ to read ordinary coefficients on the bundle stack. The Hecke action still uses the half-determinant gerbe. Denote spectral action by $\ast$, and write $\alpha_N(L)=L\ast N$. For a finite-dimensional $G$-module $T$, let $\T\in\dg\otimes\rr$ be its universal crystal in !-unit normalization. Let $\HH_T$ denote the single moving Hecke operation. With $\tau$ interchanging factors, we claim
\begin{equation}\label{eq:8}
 \HH_T(N)\simeq \tau({\rm id}\otimes\alpha_N)(\T)
 \quad\text{in }\ac\otimes\dg .
\end{equation}

\lab{Proof by recovery from the integrated functor}
Use the crystal of categories $\bb=\Rep(G)$ on ordinary Ran obtained from the constant symmetric monoidal category on $C$ as in \cite[\S B.11]{II}. For a finite-type scheme $Y$ mapping to $\ra$, write $\bb_Y$ for its category of sections there. A local-to-global functor $F$ to a category $\mathcal E$ as in \cite[\S11.1.1]{II} has values $F_Y:\bb_Y\to\mathcal E\otimes\mathrm{DMod}(Y)$. Write $\bar F$ for its integral on Ran using compactly supported de Rham cohomology. The recovery formula of \cite[\S\S11.1.4--8]{II} identifies $F_Y$ with
\[
 \bb_Y\xrightarrow{(\mathrm{graph})_!}\bb_{\ra\times Y}
 \simeq \bb_{\ra}\otimes\mathrm{DMod}(Y)
 \xrightarrow{\bar F\otimes{\rm id}}\mathcal E\otimes\mathrm{DMod}(Y).
\]
The first component of the graph is the given map to Ran. Write $\one_Y$ for the !-tensor unit. We use this formula with $Y=C$ mapping by the singleton.

For the first functor let the local Hecke action act on $N$ externally tensored with the !-unit. For the second take local spectral localization followed by $\alpha_N$ on its $\rr$ factor. Both are functors of the required kind by \cite[Theorem 15.1.7(b), \S\S15.5.1--2 and H.6.1]{II}, restricting from unital to ordinary Ran. The critical notation there agrees with the half-twisted category by \cite[\S9.1, (9.2)]{II}. By \cite[\S\S H.6.8--9]{II} the first integral is the Ran convolution action on $N$. The second is integrated spectral localization acting on $N$, by continuity. Theorem 1.2.4 of \cite[I]{GR} identifies these functors naturally in $N$ and the entire Ran input.

We use this identification before inserting any object from the curve. In particular, the two functors agree on morphisms between Ran inputs and compatibly with morphisms in $N$. The action in \cite[I, \S1.2.1]{GR} is explicitly the one through naive Satake. At the local level \cite[Theorem 15.1.7(b)]{II} identifies the relevant action as the composite with the spherical action on $\ac\otimes\mathrm{DMod}(Y)$.

\lab{Functoriality check}
For a test $Y$ the first map sends $b\in\bb_Y$ to $b\cdot(N\boxtimes\one_Y)$. It is linear over $\mathrm{DMod}(Y)$ and compatible with restriction since the action is an action of a crystal and !-pullback preserves the unit. The second sends $b$ to $(\alpha_N\otimes{\rm id})\mathrm{Loc}^{\rm spec}_Y(b)$ with the same compatibilities. Integration acts on the last factor only. Thus the same graph direct image is precomposed on both sides of a natural equivalence of integrated functors. In particular the comparison commutes with maps in $N$ and $T$. Testing only skyscrapers on $C$ would lose this information.

\subsection{A direct proof on the singleton graph}
Let $\iota:C_{\DR}\to\ra$ be the singleton and $g=(\iota,{\rm id})$. For either functor $F$ of Section 7, the formula required is
\begin{equation}\label{eq:8a}
 F_C\simeq (\bar F\otimes{\rm id}_{\dg})\,g_!,
 \qquad g_!:\bb_C\longrightarrow \bb_{\ra\times C}
                   \simeq\bb_{\ra}\otimes\dg .
\end{equation}
The coefficient crystal on the product is pulled back from the first factor. We give the proof because \cite[Remark C.4.11]{II} warns that general pseudo-proper !-pushforward need not satisfy base change.

\lab{Construction}
Use the presentation by nonempty finite sets and surjections \cite[\S\S B.1.1--3, B.8.4--6]{II}. Sections on $\ra\times C$ are the compatible limit over the schemes $C^I\times C$, with de Rham spaces understood. At each stage extension by the second factor tensors the category by $\dg$. Tensoring with $\dg$ commutes with this limit since $\dg$ is dualizable. The same tensor description for a constant output is legitimate here. The half-twisted $\ac$ is compactly generated by \cite[I, \S1.6.4]{GR}, hence dualizable. Alternatively take the constant-output identification directly from \cite[\S11.1]{II}. The graph on this chart is the closed immersion
\[
 i_I:C\longrightarrow C^I\times C,\qquad x\longmapsto((x)_{i\in I},x).
\]
Write $\dg_S=\mathrm{DMod}(S)$. For a closed immersion $i:S'\hookrightarrow S$ of finite-type schemes and a crystal with section category $\mathcal M$ on $S$, restriction is $i^!\otimes{\rm id}$ into $\dg_{S'}\otimes_{\dg_S}\mathcal M$. Its left adjoint is $i_!\otimes{\rm id}$ by the projection formula and \cite[proof of Lemma C.4.8, (C.14)]{II}. The unit stays invertible by Kashiwara. These adjunctions commute with maps of crystals by linearity.

A surjection $J\twoheadrightarrow I$ gives a closed repetition diagonal $d:C^I\times C\to C^J\times C$. Since $i_J=d\,i_I$, we have
\[
 d^!(i_J)_!\simeq d^!d_!(i_I)_!\simeq(i_I)_!.
\]
The identifications are coherent by composition of adjunctions, including bijections. Thus the $(i_I)_!$ assemble. Mapping their value into a compatible family gives the limit of maps on $C$ into its graph restriction by the stage adjunctions. This diagram is canonically constant and the index has contractible nerve, since the singleton is terminal in the surjection category. This proves the asserted graph adjunction. The graph restriction at stage $I$ is pullback along $i_I$, identified with the singleton restriction by the unique surjection $I\to\{1\}$. The comparison of adjunctions is the mate of that restriction identity using $d^!d_!\simeq{\rm id}$. There is no base change along an arbitrary pseudo-proper morphism in this verification.

\lab{Recovery}
The stage formula makes $F_{\ra\times C}g_!\simeq g_!F_C$, with constant coefficients on the right. Integrating the first factor after the latter graph pushforward is the identity by composition of left adjoints, since $\mathrm{pr}_2g={\rm id}$. On the left the result is $(\bar F\otimes{\rm id})g_!$. For clarity, the last integration is the left adjoint of pullback by the projection on the constant output. Tensoring that adjunction with the identity of $\dg$ gives the indicated partial integral. The unit for the graph followed by the projection is the unit for the identity of $C$, by the triangle identities. Thus the identification is one of functors, with no choice of scalar depending on a test point. This proves \eqref{eq:8a} using closed immersions on schemes.

Evaluate the recovered functors on $T\otimes\one_C\in\Rep(G)\otimes\dg$. Spectral localization on the singleton evaluates the universal flat torsor at the section of the formal disk, whose de Rham space is that of the section. This is $\T$ by \cite[(4.1)--(4.2)]{G}, compare \cite{FR} for the calculation with tests. The automorphic value is $\HH_T(N)$. This gives \eqref{eq:8} naturally in both variables.

\lab{Normalization check}
For $T=\one$ we recover $N\boxtimes\one_C$. More generally, !-tensoring with a test $D\in\dg$ and integrating \eqref{eq:8} gives the action of $(\lambda_D\otimes{\rm id})\T$, with $\lambda_D(W)=R\Gamma_{\DR}(C,D\otimes^! W)$. For $D=x_*\C$ this is evaluation at $x$ with no additional shift. The construction uses the same natural comparison for every $D$.

\section{Diagonals and the framed kernel}
\lab{Ordered operations} For two operations in independent coordinates, restrict by exceptional pullback along the diagonal. Then
\begin{equation}\label{eq:9}
 ({\rm id}\otimes\Delta^!)(\HH_{T'}\otimes{\rm id})\HH_T(N)
 \simeq\HH_{T'\otimes T}(N).
\end{equation}
Indeed, before pullback the two universal crystals are externally multiplied and their spectral factors act successively. On elementary tensors the comparison is the associator $L'\ast(L\ast N)\simeq(L'\otimes L)\ast N$ with both curve factors retained. Naturality and continuity in each variable extend it to the two universal objects. Now $\Delta^!$ gives !-tensor and evaluation is tensorial. Iteration gives the ordered small diagonal. No assertion about exchanging modifications or extending an identity from the distinct-point locus enters.

\lab{Specialization of the framed action}
We prove next that $\HH_T$ for minuscule $T$ preserves locally bounded holonomic complexes of geometric origin, including with extra curve factors. This means the assertion on each smooth finite-type test chart, using the simple factors of cohomology as in \cite[\S5.1]{F}. On varieties we use closure under the six operations \cite[Proposition 5.1.7.1]{F}. On irreducible flat systems the condition gives occurrence in smooth projective cohomology on a dense open by \cite[Definition 5.1.2.1 and Remark 5.1.2.2]{F}. We only use these statements for bounded holonomic inputs.

Let $p:\mathcal P\to C$ be the framed affine Grassmannian for $H$, with unit section $u$. The normalized label $S$ is obtained by $\mathrm{nv}$ followed by inverse Satake in \cite[\S1.6.6, Theorem 1.7.2, \S1.7.6]{II}. The monoidal passage to the nonrenormalized category gives its right convolution on the framed space \cite[\S\S1.5.1--3]{II}. These are factorization constructions in the sense of \cite[\S0.4.6]{II}, hence give over the singleton a $\dg$-linear action with relative convolution. Set
\[
 \Phi(M)=u_*M\star S,\qquad K=\Phi(\one_C),\qquad M\in\dg .
\]
Convolving the unit section gives the framed coefficient since the first modification is fixed to be trivial. The descent to the bundle correspondence is checked in Section 10.1. The equivariant quotient allows the auxiliary $\rho(\omega_C)$ convention to be removed here \cite[(1.3), \S1.5.8]{II}.

For $x\in C$ tensor the $\dg$-linear adjunction $x_*\dashv x^!$ with the framed category over $\dg$. The fully faithful left adjoint remains so. The projector acts by $x_*\C$, hence equals $i_{x,*}i_x^!$ for the fiber inclusion by proper base change and projection formula on bounded stages. Kashiwara identifies its image with the fiber category. Thus restriction of the framed action on the unit gives the actual fixed-point kernel.

Concretely, the projector comparison on a stage $P$ is $p^!x_*\C\otimes^!D\simeq i_{x,*}i_x^!D$ for $D$ supported there, since $x$ is proper and the projection formula applies to the closed inclusion $i_x$. The comparison is compatible with increasing $P$. This argument specializes the composite of the factorization functors on the framed unit. It requires no identification of fibers of general equivariantizations. The fixed label alone gives no statement about twisting along $C$. Concretely $\Phi(x_*\C)=x_*\C\otimes^!K$ with the action taken through $p$. In the fiber summand the input is the fixed unit modification, and the specialized action is fixed-point convolution by the restricted label. Thus the comparison identifies $i_x^!K$ including its cohomological shift.

Here the framed space over the singleton is the usual one-point Grassmannian. On a reduced test mapping to $C$, the data in \cite[\S B.1.8]{II} are an $H$-bundle trivialized off the graph, exactly the ordinary moving modification. Taking de Rham spaces therefore gives the same test functor. Disk frames realize its local lattice description.

\section{Why a line on the curve suffices}
The input specializes to $T$ by \cite[\S\S B.11.6--8]{II}. By \cite[Example 1.7.4]{II} the fixed kernel for highest weight $\gamma$ is the intersection complex on the orbit closure of $\lambda=-w_0\gamma$ in that convention. The inverse double coset carries label $\gamma$. Fix the orientation of \eqref{eq:8} throughout. Converting a right to a left action uses the flip and the Chevalley involution \cite[\S1.5.4, Corollary 1.8.2, Warning 1.8.6]{II}. This reindexing is covariant. The geometricity proof works in either convention applied consistently to every label. For minuscule $\lambda$ the orbit is closed and smooth, with a rank-one coefficient up to shift. Positive loops act through evaluation there, since conjugating the first congruence subgroup gives a subgroup of positive loops by the minuscule inequalities. Changes of parameter fix the coweight section and commute with constant $H$. Thus the orbit over $C$ in the framed space is $Y=C\times H/P_\lambda$.

\lab{Support requires a finiteness argument}
Rigidity of the label gives a continuous right adjoint to $\Phi$, namely $N\mapsto u^!(N\star S^\vee)$ with the right dual. Hence $\Phi$ preserves compact objects. The !-unit on $C$ is compact. Thus $K$ is bounded coherent at some finite stage, since the framed category is the colimit by fully faithful closed pushforwards preserving compacts. Stage compacts generate and every finite diagram of cones and retracts can be formed at a common larger stage.

Off $Y$ take affine pieces of the stage trivializing the gerbe and embed each over an affine curve open $W$ with \'etale coordinate $t$ into $W\times\mathbb A^n$ by a closed immersion. The closed pushforward restricts exceptionally to zero on $t=c$ for every $c\in\C$ by the fiber calculation. In left modules this restriction is computed up to shift by the cone of $t-c$, using the two-term resolution over functions. Hence on each cohomology of affine sections every $t-c$ is invertible. A nonzero such vector space would contain a copy of $\C(t)$, impossible since D-coherence gives at most countable dimension while the elements $1/(t-c)$ are linearly independent. This proves support. Without coherence $\C(t)$ itself is a counterexample.

\lab{The root on the orbit}
For the original and modified adjoint lattices put $A_i=\Lambda_i/(\Lambda_0\cap\Lambda_1)$. In the common meromorphic bundle the invariant pairing modulo regular functions pairs the two quotients perfectly into simple principal parts. Indeed the exponents in a coweight frame are $0,\pm1$, and opposite nonzero root spaces contribute dual lines. The torus contributes nothing. This proves local freeness and compatibility with base change. The principal part is in the normal line of the graph, namely $T_C$. With $a=\dim H/P_\lambda$ the two modification sequences give
\[
 A_1=A_0^\vee\otimes T_C,\qquad
 D_{01}=\det A_1/\det A_0,\qquad
 R_{01}=(\det A_0)^{-1}\otimes\kappa^{-a},\qquad R_{01}^2=D_{01}.
\]
Here $D_{01}$ is the ratio of adjoint determinants of cohomology. In \cite[proof of Proposition 10.1.11]{II}, (10.5) is the local Tate line $D_{01}^{-1}$, whereas (10.6) is $D_{01}$. The critical convention inverts the Tate line. The two elementary modification sequences establish the ratio on the whole orbit independently of the comparison on the formal completion. This equivariant root formula agrees with the single-modification calculation in \cite{BD,EFK}. The root is used on ordered modifications only. A theta trivialization need not preserve factorization \cite[Remark 1.1.4]{II}.

\lab{Sign check}
Write $\Lambda_1=\Ad(t^\lambda)\Lambda_0$ locally. A positive exponent gives a quotient generated by a constant root vector in $A_0$. Its opposite gives $t^{-1}$ times the opposite vector in $A_1$. Replacing $t$ by $ct+O(t^2)$ scales the principal-part basis by $c^{-1}$, giving $T_C$ and the power $\kappa^{-a}$. Choosing a different theta characteristic changes the root by the corresponding two-torsion line to the power $-a$. The construction only compares roots of the same determinant, even for odd $a$.

\section{Perfection of the unknown coefficient}
Untwist $K$ on $Y$ by $R_{01}$. Denote the result by $K_Y$ and its exceptional pullback along the coweight section by $U$. On the big cell $B\simeq\mathbb A^a$ a section of $H\to H/P_\lambda$ and equivariance identify $K_Y$ with $U\boxtimes\one_B$. By $\dg$-linearity this identifies the corresponding restriction of $\Phi(M)$ with $(M\otimes^! U)\boxtimes\one_B$ for all $M$. The functor $M\mapsto M\otimes^!U$ preserves compacts. Indeed closed pushforward after retwisting reflects compactness by continuous full faithfulness. Big-cell restriction preserves it by continuity of open direct image. Finally external product with $\one_B$ reflects it by the same full faithfulness test, since $\one_B$ is compact with derived endomorphisms $\C$.

\lab{Test on the free module}
Use the identity-map case of the universal local acyclicity criterion \cite[Definition 3.4.2 and Proposition 3.4.10]{Ker}. Here are details using left crystals normalized with unit $\OO_C$. Write $V$ for the underlying $\OO_C$-complex of $U$ and $D_C$ for the differential operators. Leibniz gives an isomorphism
\[
 D_C\otimes_{\OO_C,\mathrm{right}} V
   \longrightarrow (D_C\otimes_{\OO_C,\mathrm{left}}U)_{\rm diag},
 \qquad P\otimes v\longmapsto P(1\otimes v).
\]
It respects balancing and induces the identity on the order graded, with locally split exhaustive filtrations on the indicated scalar sides. The free module is compact since maps out compute derived quasi-coherent sections on the curve. Thus the right side is bounded D-coherent. The left side is induced by a locally right-free faithfully flat module. It follows that $V$ is bounded and its cohomologies are coherent over $\OO_C$. The filtration argument takes place before passage to cohomology. In a coordinate $t$ the image of $\partial_t^j\otimes v$ is
$\sum_{i=0}^j\binom ji\partial_t^{j-i}\otimes\nabla_{\partial_t}^i v$.
The triangular inverse is obtained by replacing $\nabla$ by $-\nabla$ in this expression on the ordered generators. No flatness of $V$ is used. To see finiteness, write finite local D-generators of each induced cohomology as sums of pure tensors. Quotienting by the function-span of their second factors gives zero after induction, hence zero. The fibers of this perfect complex are shifted lines in one common degree by fixed-point Satake. Cancelling unit entries in a finite free model at each local ring leaves exactly one generator. We obtain a flat line up to shift.

Translates of the big cell give lissity everywhere. The flag variety is simply connected, so the line on $C\times H/P_\lambda$ is pulled back from $C$. This is an algebraic assertion by proper Riemann--Hilbert \cite{RH}. Denote the resulting flat line, with the shift suppressed, by $U_T$. We will remove just this line before making any claim about geometric origin.

\lab{Two points where an argument by fibers fails}
First, the support calculation of Section 9 does not by itself force lissity. For $j:C-\{x\}\to C$ and $i:\{x\}\to C$, take the Verdier dual of $j_!\C\oplus i_*\C$. All its costalks are lines in degree zero, while the original object has zero specialization from the missing point to nearby points. This gives a regular holonomic counterexample via Riemann--Hilbert.

Second, a compact D-module can fail to be coherent over functions. A skyscraper already has this property. It is preservation of compactness on the free $D_C$ input which proves the required perfection. The adjunction for the entire functor $\Phi_T$ is essential here.

\lab{Scope of the coefficient}
At this stage the isomorphism to a shifted pullback in the specified root is on the framed space. We have neither assumed that $U_T$ is trivial nor identified the whole positive-loop equivariance datum by a finite-jet argument. The next section works with actual frames on finite-type tests. Section 10.2 proves the needed finite order, and Sections 10.3--4 give an independent strengthening.
\subsection{Finite-type charts and descent}
We now separate the line from the rest of the global coefficient. Use the category with the half-determinant gerbe and trivial additional gerbe \cite[(9.1), \S9.5.1]{GL}. The global modification groupoid maps to the local one by restriction to the disk, with both squares Cartesian in \cite[(10.2)]{II}. This is the full groupoid. Its formal completion (10.3) alone would lose the nonidentity orbits. On a minuscule support, holding either bundle and the moving point fixed gives a flag variety, with opposite orientation for the reversed projection.

\lab{A disk frame over a finite-type base}
For a smooth finite-type chart of the target bundle, point and any auxiliary factors, denote its pulled-back modification space by $M$. It is a smooth proper flag bundle over the chart. The coefficient on $M$ is the restriction of the spherical kernel via the local groupoid, in the ratio twist. Choose frames for precisely the bundle used in Section 8, over $M$ itself if necessary.

Such a frame exists over an affine \'etale refinement of $M$ of finite type. Indeed the restriction of the bundle to the graph is a torsor for the smooth group $H$, hence admits sections \'etale locally. Over each affine chart extend the section successively to the nilpotent thickenings of the graph. Each thickening is affine and the torsor on it is smooth affine, so formal smoothness gives the lifts. Their compatible system is a map to the formal frame torsor. After this pullback, the kernel is read on the framed orbit by the definition of the Hecke action \cite[\S\S1.5,10.1.2,15.1.7,15.5.1]{II}. We use no derived direct image along the space of all frames. For convolution of a bounded sequence, choose these frames for the successive original bundles on the chain itself.

\lab{What descends}
Write $\HH_T^0$ for the operation obtained by tensoring the moving output with the inverse flat line $U_T^{-1}$ in !-normalization. In frames, in the intrinsic root $R_{01}$, the coefficient after removal is shifted constant. In the bundle trivialization $R_{01}$ differs from the ratio of the two bundle roots by a $\mu_2$-torsor, by the two modification sequences. Thus after the indicated \'etale pullback the coefficient is a shifted algebraic sign line. The coefficient is therefore a shifted flat line by ordinary \'etale descent. We do not need the descent isomorphism to be trivial.

On each connected chart component take a dominating \'etale chart and shrink to a dense open with a finite \'etale multisection. This is possible by taking the closure of a point over the generic point and shrinking. Compose with the sign cover. The pulled-back line is algebraically trivial with connection. Trace therefore splits the line on the open from the direct image of the unit by a finite \'etale map. This proves geometric origin by \cite[Definition 5.1.2.1]{F}. The use of an algebraic trivialization matters here. A connection $d-dx$ on the affine line has trivial analytic monodromy and is irregular at infinity.

\lab{Compatibility with frames}
In terms of arrows, the map to the local groupoid pulls back the coefficient and the relative determinant. After a chosen frame this map lifts to the framed Grassmannian, so transitivity of exceptional pullback gives precisely $K$ there. This calculation uses the actual arrow, including its orientation, regardless of which of the two flag projections will subsequently be used for integration. It avoids assuming that a shift, a line or a chosen trivialization on the opposite orbit is the same as the original one.

\subsection{Geometricity without a normalization guess}
\lab{An algebraic check on descent}
The trace argument already suffices. In fact a flat algebraic line trivialized over a degree-$n$ finite \'etale cover of a dense open of a smooth connected chart has trivial $n$th tensor power on the chart. Take the norm of the horizontal section. Locally along any prime divisor write the resulting rational horizontal section as $f$ times a regular frame of the power. Then $df/f$ is a regular one-form by horizontality. Its residue is the order of $f$, which must be zero. Normality extends the section and its inverse everywhere.

\lab{Action on charts}
In the chosen gerbe trivializations the operation on the target chart is computed by pulling the input to $M$ along the other bundle projection, !-tensoring with the coefficient, and properly pushing along the flag projection. This is the defining pull-tensor-push action in \cite[\S9.5.1]{GL}, restricted via the Cartesian diagram (10.2) of \cite{II} and proper base change. The same description holds for a chain by iterating the formula and the projection formula. The order of its factors is fixed. With the line removed all three operations preserve bounded holonomicity and geometric origin by \cite[Proposition 5.1.7.1]{F}.

For precision, a finite-type test into the source stack can be compared with a smooth finite-type atlas of a quasi-compact open containing its image. The comparison has \'etale local sections after smooth base change to the test. Geometric origin checked there descends by stratifying the test into smooth locally closed pieces admitting finite \'etale multisections of the refinement. On each piece use trace and then glue by the open-closed triangles. Finitely many strata suffice by noetherian induction. Holonomicity and boundedness are local in this calculation. In particular the argument works with additional curve factors and on the non-quasi-compact bundle stack.

\lab{Independent finite-order proof}
Take $N$ to be the object corresponding to the dualizing !-unit on $\Bun_H$ in the fixed theta trivialization. It is locally geometric and $Q^!N=\C$ at any bundle $Q$ in this trivialization. Apply $\HH_T^0$ successively in $m=\dim T$ variables. Restrict exceptionally to $Q$ and to the small diagonal. Each removed line contributes the same inverse factor. By \eqref{eq:9} this geometric complex contains
\[
 (U_T^{-m})^!
\]
as a retract, since $\det T=\one$ splits from $T^{\otimes m}$. The projector acts on the representation side. No symmetry of ordered modifications is assumed. The rank-one system is therefore geometric, so has finite image by \cite[4.2.9(a)]{Del} on a witness open, which surjects on $\pi_1(C)$. Thus $U_T$ has finite order. Properness of $C$ ensures the algebraic and analytic assertions agree. Restoring $U_T$ proves the desired preservation for $\HH_T$.

This proves all the geometricity needed below. It uses no eigenobject or point-supported automorphic object, and testing only $T$ together with $T^\vee$ would not suffice to exclude opposite infinite twists.

\subsection{A sharper bound from ordered convolutions}
We give a second proof of finite order on the framed Grassmannian. It is independent of graph recovery, the bundle stack and the rank-one monodromy theorem. In this section $U_T$ denotes the unshifted flat line in the root $R_{01}$ of Section 9, for a fixed theta characteristic and a consistent orientation. Use $U_{\one}=\one$ for the trivial representation.

\lab{Claim}
For irreducible minuscule labels $T_1,\ldots,T_s$ one has
\begin{equation}\label{eq:10}
 \one\subset T_1\otimes\cdots\otimes T_s\quad\Longrightarrow\quad
             U_{T_1}\otimes\cdots\otimes U_{T_s}\simeq\one .
\end{equation}
In particular the classes of these lines depend multiplicatively on the central characters. We prove the implication first.

\lab{An identity summand}
Convolve the labels over the same moving point starting at $u_*\one_C$. Relative monoidality splits off the unit section before removal of any line, since invariants split by reductivity. Remove the line of each step in !-normalization. By $\dg$-linearity, exceptional restriction of this stripped convolution to the unit contains the inverse of the product in \eqref{eq:10} as a retract. We will show that on a nonempty connected Zariski open of $C$ this restriction is a constant complex. The geometric description in this paragraph takes place on the framed space, with relative convolution as in \cite[\S1.5]{II} and \cite[\S9.1]{GL}.

Explicitly, the space of composable arrows is the iterated fiber product of the local Hecke groupoid over its object stack, with the first bundle framed. Its restriction to the prescribed orbits is the chain used below. The input on this space is the ordered !-tensor of the pullbacks of the equivariant coefficients. Composition remembers just the last lattice in the initial meromorphic framing. For two arrows this is the definition of twisted convolution, and the general case follows by composing proper direct images on bounded supports and using the projection formula. No symmetrization in this chain space is required.

\lab{The chain over a coordinate open}
Take a connected open $W$ with \'etale parameter $t$. The function $z=t(y)-t(x)$ identifies the completed disk in $y$ along $y=x$ with the formal disk over $W$. No injectivity of $t$ away from the graph is required. The chain of successive modifications from the standard framed bundle over $W$ is therefore $W\times D$, for the fixed-disk chain $D$. Each step is a flag bundle for the preceding bundle on the closed section. Thus $D$ is smooth and proper. The map remembering the final modification is proper into a separated bounded stage. Boundedness follows by adding the pole bounds for a faithful representation and its dual along the chain. Let $F\subset D$ be the possibly singular fiber with final modification the identity. Over $W$ this fiber is $W\times F$.

Write $R_i$ for the ordered roots in Section 9. Their product is a root of the final relative determinant. Indeed choose a common smaller lattice and take successive determinant ratios. For the adjoint lattice one can use $z^s\Lambda_0$ since minuscule steps give
\[
 z\Lambda_{i-1}\subseteq\Lambda_i\subseteq z^{-1}\Lambda_{i-1}.
\]
The ratios telescope compatibly with base change. All determinants can be computed between $z^s\Lambda_0$ and $z^{-s}\Lambda_0$ by the lattice inclusions. In a local orbit frame each one-step quotient is a sum of vector bundles on the graph, so formation of the intermediate determinants commutes with pullback. This describes the relative twist of convolution on the entire chain. All ensuing operations take place over the finite-type chain, including the comparison of roots over the final identity.

\subsection{The central character controls the line}
\lab{Constancy over the coordinate open}
In the product root, the stripped coefficient on $W\times D$ is pulled from $D$ up to shift. Indeed choose simultaneous affine \'etale charts $D'\to D$ carrying formal frames of the successive disk bundles, as in Section 10.1. These choices concern the fixed-disk variety only. Pull them back to $W\times D$. On $W\times D'$ the coefficient in that root is a shifted !-unit by Section 10 and the convolution formula. On overlaps the transition maps between these identifications are horizontal automorphisms of the shifted unit. On a smooth scheme these are locally constant scalars, and the negative self-extension groups vanish. Thus the descent of this line is ordinary descent. Since $W$ is connected, every such scalar on $W\times(D'\times_D D')$ comes from the second factor. Restricting to any single point of $W$ recovers the descent data on $D$.

\lab{The total root at the identity}
Let $a_i=\langle 2\rho_H,\lambda_i\rangle$ be the orbit dimensions. The trivial constituent in \eqref{eq:10} implies that the sum of the highest weights is in the root lattice of $G$. With either consistent orientation the sum of the $\lambda_i$ is therefore in the coroot lattice of $H$. Hence $a=\sum a_i$ is even. In the product of the roots the curve factor becomes $\kappa^{-a}=\omega_C^{-a/2}$. Trivialize it by $(dt)^{-a/2}$ on $W$. In the coordinate $z$ each quotient determinant is pulled back from $D$ and the simple principal part $z^{-1}$ corresponds to the vector dual to $dt$. Thus the square isomorphism is pulled back as well. In particular on $W\times F$ the comparison with the canonical final unit root is a sign torsor pulled from $F$. There is no need to choose a square root of $dt$.

By proper base change to the unit, the stripped restriction is consequently $\one_W\boxtimes V$ for a complex of vector spaces $V$, obtained by integrating on $F$. One uses exceptional pullback of the !-unit, giving the dualizing object even on a singular fiber. This computation uses no smoothness of $F$. Taking cohomology shows that the shifted line is a direct summand of a constant local system, so is constant on $W$ and hence is trivial on $C$ by surjectivity on fundamental groups and proper Riemann--Hilbert. This proves \eqref{eq:10}.

\lab{Central order}
Suppose a word of minuscule labels has trivial total central character. Take a constituent $B$ of its product. Then $B^\vee$ occurs in some tensor power of $\Ad$ since $\Ad$ is self-dual and faithful on $G_{\rm ad}$. For a nontrivial minuscule $T$ one has $\Ad\subset T^\vee\otimes T$. Append sufficiently many copies of this pair to get an invariant. Each appended pair has trivial line product by \eqref{eq:10}, proving the same for the original word. The trivial-center case is vacuous. Every nonzero central character has a minuscule representative by Section 11. Applying the word result to two labels and a dual representative of their product gives a homomorphism
\begin{equation}\label{eq:11}
 X^*(Z(G))\longrightarrow\operatorname{Pic}^{\nabla}(C),\qquad
 \chi_T\longmapsto[U_T],\qquad U_T^{\otimes\operatorname{ord}(\chi_T)}\simeq\one .
\end{equation}
Here $\operatorname{Pic}^{\nabla}(C)$ is the group of isomorphism classes of algebraic lines with flat connection. The relation for a label and its dual follows from \eqref{eq:10}, so replacing a representative by another in the same central class leaves the image unchanged. For the order bound apply the trivial-central-character argument to $\operatorname{ord}(\chi_T)$ copies of $T$, appending dual pairs if needed. The resulting relation is an upper bound on the order, with no canonical trivialization asserted.

\lab{Application to the quintic}
For $G=\Spn_{52}$ the central character group is $(\Z/2)^2$. Denote the vector and two spinor lines by $U_v,U_+,U_-$. In type $D_{26}$ the sum of the two spin weights agrees with the vector weight modulo the root lattice, the integer vectors of even coordinate sum. Equation \eqref{eq:11} gives
\[
 U_v^2\simeq U_+^2\simeq U_-^2\simeq\one,\qquad
 U_+\otimes U_-\simeq U_v.
\]
The orbit dimensions are $50,325,325$. For fixed kernels, changing the chosen orbit root by changing $\kappa$ multiplies both spinor lines by the same two-torsion factor and leaves the vector line unchanged. The relations are invariant. This computation does not identify any of the three lines with a particular character.

\section{Selection of a prescribed lift}
Let $e:\pi_1(C)\to G(\C)$ be dense, $B=\Ad$, $E=B_e$ geometric, $h=g(C)\ge2$, $b=\dim G$. For trivial center $B$ is faithful and generates all representations by tensor products, duals and summands. For nontrivial center take one minuscule label for each nonzero weight class modulo roots. A shortest representative moved to the dominant chamber has all pairings with positive coroots at most one, since subtracting the corresponding root otherwise shortens it. Together these representations are faithful since their kernels are central and the characters separate the center.

\lab{A selector on the derived stack}
Let $\mathcal B_{\rm ad}$ be the universal adjoint flat bundle. In ordinary cohomological degrees put
\[
 L=R\Gamma_{\DR}(C,E^\vee\otimes\mathcal B_{\rm ad}),\qquad
 d_0=(2h-2)b^2,\qquad A=\Sym^{d_0+1}L .
\]
Both are perfect and commute with derived base change. Indeed filter the relative de Rham calculation by form degree and push the vector bundle pieces along the proper smooth curve. The differential only needs to be linear over the test base. Take the Koszul symmetrizer on the spectral complex. For any complex point $z$ the two systems $E,B_z$ have equal rank, and $E$ is simple by simplicity of the Lie algebra. A nonzero map in either direction forces isomorphism, even for nonsemisimple $B_z$. Otherwise duality and Euler characteristic leave only degree one of dimension $d_0$. Therefore
\[
 z^*A\ne 0\quad\Longleftrightarrow\quad B_z\simeq E .
\]
Indeed on the left the all-odd case gives a vanishing exterior power. In the isomorphic case the degree-zero factor survives.

Use Riemann--Hilbert on the proper curve to compare complex points with representations. An intertwiner conjugates the algebraic images. The second lies in $\Ad G$ with full dimension, hence equals it. The normalizer induces an automorphism, inner up to finitely many diagram choices, including triality. Lifts after fixing the projection differ by characters to $\Gamma=Z(G)$. There are finitely many, each dense, with stabilizer $\Gamma$. At each such point the tangent complex $R\Gamma_{\DR}(C,B_z)[1]$ has only degree zero by density and duality. The stack is locally of finite presentation with perfect cotangent complex and affine finite-type diagonal \cite[\S3]{G}. Thus these points have smooth classical Deligne--Mumford neighborhoods by openness of cotangent amplitude zero. Here one first restricts to the locus of unramified inertia, then uses the smoothness criterion on \'etale charts. Derived Nakayama on finite-type charts excludes support on the closed complement. Indeed a nonzero perfect complex on an affine derived chart of finite presentation has a nonzero derived fiber at some closed point of its classical truncation, by applying ordinary Nakayama to the highest nonzero cohomology locally. The same test applies on every open disjoint from the finite list. On quasi-compact \'etale charts of this smooth locus each framed point pulls back to a finite set of closed points, exhausting support by the Jacobson property.

On the smooth Deligne--Mumford locus the inverse image of each gerbe on a quasi-compact \'etale chart is closed. After base change to its framing the fiber is discrete and of finite type by the finite-type diagonal, so its image is a finite set of closed complex points in the chart. Thus each gerbe is relatively closed in the support. The support itself is closed in $Z$ by perfectness, so each gerbe is closed in $Z$. Glue the restriction of $A$ off all other gerbes to zero off the chosen gerbe. This splits off a perfect $A_e$ with $e^*A_e\ne0$. Ideal-power filtrations on its coherent cohomologies, bounded on finitely many charts near the support, give
\[
 A_e\in\operatorname{Thick}_{\rr}(e_*\C).
\]
Indeed, writing $j:B\Gamma\to Z$ for the gerbe, the chosen point factors as $j$ after the finite \'etale atlas of $B\Gamma$. The framed point pushes forward the regular representation on $B\Gamma$, containing every simple. This handles nilpotent thickenings without lifting a projector from a fiber.

In more detail, the complement of the chosen gerbe and the complement of the union of the others cover the stack. On their intersection the complex is zero, so the gluing gives a direct summand. On the smooth locus each coherent cohomology sheaf is killed by a power of the ideal of the gerbe, by noetherianity on the chosen charts. Every graded piece comes by closed pushforward from $B\Gamma$. Truncation then builds $A_e$ by finitely many cones and retracts.

\subsection{Nonvanishing and extraction}
\lab{Testing nonvanishing}
By \cite[I, Theorem 6.1.3(1),(4), and V]{GR}, the irreducible parameter $e$ has a nonzero underlying regular holonomic eigenobject $F_e$. Its spectral action is by $e^*$ by the point projection formula. More explicitly the spectral point object used here is the direct image from the framed point. It is nonzero, as seen on the smooth locus by its regular representation. Tensoring it by a perfect complex amounts to tensoring by that complex's fiber. The equivalence transports both assertions. Density excludes parabolic reduction. Choose a bundle $P$ detecting it by exceptional pullback on a finite-type chart. In the theta trivialization take $\delta_P=P_!\C$. The map from the point is representable and quasi-compact on every finite-type open by the affine diagonal. Form !-pushforward there for holonomic objects and glue by smooth base change. The result is locally geometric. On an exhaustion by opens containing $P$ the mapping complexes into $F_e$ identify compatibly by holonomic adjunction with $P^!F_e$. Thus for a perfect $R$,
\[
 \operatorname{RHom}(R\ast\delta_P,F_e)
 \simeq (e^*R)^\vee\otimes\operatorname{RHom}(\delta_P,F_e).
\]
This uses dualizability of $R$ and the identification $R^\vee\ast F_e\simeq(e^*R)^\vee\otimes F_e$. In particular $M=A_e\ast\delta_P\ne0$. We need no geometric-origin assertion for $F_e$.

\lab{Geometric input to the averaging operation}
The differential embeds $B$ as a summand of $T_0^\vee\otimes T_0$ for any nontrivial minuscule $T_0$. Thus $\HH_B$ preserves geometric origin by \eqref{eq:9} and Section 10. In \eqref{eq:8} tensor with $(E^\vee)^![-2]$ and integrate on $C$. A unit-normalized flat bundle corresponds to the ordinary local system shifted by $[2]$. Integration after the indicated shift consequently gives exactly $L\ast N$. An erroneous odd shift would reverse the vanishing test in Section 11. Indeed the !-product of two shifted local systems on a complex curve retains just one shift $[2]$, since the diagonal has real codimension two. The idempotent defining $A$ is applied in $\rr$ before acting. Geometricity follows by closure under retracts of the ordered calculation and needs no identification of this idempotent with a permutation of geometric correspondences.

On each finite-type target chart the minuscule correspondence with the moving point is a proper flag fibration over the chart times $C$. Its source meets only a quasi-compact part of the bundle stack. Pull back the preceding input there, tensor with the kernel and push forward. These calculations can be made on schemes by pulling back the bundle to the chart and taking its flag bundle. They also work with extra curve factors. Proceed backwards for the finite number of operations, using properness of $C$. Thus the ordered power of the average applied to $\delta_P$ is locally bounded holonomic of geometric origin. So is its retract $M$.

\lab{Extraction}
For each required label $T$, $\HH_T(M)\ne0$ by \eqref{eq:9} with the dual and the unit retract. Choose $Q$ giving nonzero $J=(Q\times{\rm id})^!\HH_T(M)$ on $C$. Apply this same operation to $R\ast\delta_P$ as an exact functor of $R$. On $e_*\C$ it gives
\[
 (Q^!K_e)\otimes T_e^!,\qquad K_e=e_*\C\ast\delta_P,
\]
by \eqref{eq:8} and $L'\otimes e_*\C=e_*e^*L'$. Replacing the regular representation by invariants would break this formula. Thus $J$ lies in the localizing span of $T_e^!$, even if $Q^!K_e$ is unbounded. Both $J$ and $T_e^!$ are compact on $C$. The ind-completion of the thick span embeds fully faithfully by compactness, so $J$ belongs to the thick span. Every simple cohomology factor is $T_e$ up to normalization, by density and long exact sequences. This proves geometric origin of $T_e$ and hence of every label.

To spell out the compactness argument, tensoring with any complex of vector spaces preserves the localizing span because the field generates its derived category under colimits. For the thick subcategory generated by $T_e^!$, mapping out of its objects commutes with filtered colimits in the ambient category. This proves full faithfulness of its ind-extension by taking a limit over the source diagram. Its image is stable under coproducts and cones, and compact objects there are retracts of objects in the thick subcategory. No compactness of $K_e$ is asserted.

\section{Central isogenies on a projective base}
\begin{thm}[Long, Theorem 5 of \cite{L}, revisited]\label{central}
Let $X$ be smooth connected projective over $\C$. Every existing lift through a central isogeny of connected reductive groups is geometric in all representations if the projected system is semisimple of geometric origin in one faithful representation. Equivalently, for a nonzero semisimple local system $S$, geometric origin is equivalent to geometric origin of $\End S$ and finite order of $\det S$.
\end{thm}
\begin{proof}
For a finite list of smooth projective witnesses, the connected algebraic monodromy of their direct sum projects onto the connected groups of the witnesses. These are semisimple by \cite[4.2.9(a)]{Del}, so the connected solvable radical projects trivially everywhere. Subquotients retain connected semisimplicity, since the closure preserves any defining flags. The dense open surjects on fundamental groups. Thus the projected image closure has semisimple identity component. The upstairs closure maps finitely onto it, so its connected radical is trivial too. All upstairs labels are semisimple. Finite-index restriction preserves the identity component. Geometric origin descends from a finite \'etale cover by composition of the witnesses on a common open with the finite map and splitting the unit by normalized trace.

First take a curve. Kill the component group of the upstairs closure. In genus zero or one the connected image is already trivial. Otherwise lift to the simply connected cover of its connected semisimple part after a cyclic cover killing the central obstruction as in Section 3. The new image is dense in the product of simply connected simple groups by finiteness and dimension. Each simple Lie ideal now embeds equivariantly in the endomorphisms of the faithful downstairs module, by differentiating the composite with finite kernel. Thus every simple adjoint system is geometric. Sections 7--11, applied separately, give every label on every factor. Tensor products and finite descent finish \ci. Here tensor closure uses K\"unneth on a common open, and faithful tensor generation follows by writing matrix coefficients as polynomials in those of the faithful module and its dual and using reductivity.

In higher dimension use the family of smooth sufficiently ample complete-intersection curves through a fixed point. Bertini with prescribed first jets gives smooth successive cuts and dominant evaluation by imposing a second general point. The Lefschetz theorem \cite{HL} gives surjectivity on fundamental groups. General curves meet the open for the downstairs witnesses, so each upstairs simple restricts to a simple geometric system there by the curve case. Apply the complex version of the section argument in Section~12.1.

For the endomorphism criterion apply the isogeny statement to $g\mapsto([g],\det g)$ from $\GL_s$ to $\mathrm{PGL}_s\times\Gm$ with $s=\rank S$. Conjugation plus the final character is faithful downstairs. Necessity follows by tensor closure and connected semisimplicity. Conversely, for an irreducible upstairs label $T$ the central kernel acts by scalars. Thus $\End T$ and a positive power of $\det T$ descend to algebraic representations downstairs. Tensor generation and the rank-one case give geometric endomorphisms and finite determinant, so the criterion recovers $T$. Dimension zero is immediate.
\end{proof}

\lab{Tensor factors}
For semisimple nonzero $S_1,S_2$ with finite determinants and $S_1\otimes S_2$ geometric, each $\End S_i$ splits from $\End(S_1\otimes S_2)$ by normalized trace on the other factor. The theorem gives geometric origin of both factors. Finite determinant matters since a line and its inverse always have trivial tensor product.

\subsection{Descent from complex curve witnesses}

In the preceding proof choose a countable algebraically closed field of definition for the variety, family, point and witness open. Choose a smooth curve parameter generic over that field. Spread just the cohomological witness on its punctured fiber as in Lemma~\ref{test}, with this field in place of $\overline{\Q}$. Keep the simple complex system on $X$ as a topological system. Formulae \eqref{eq:4}--\eqref{eq:5} apply over $\C$, without defining it over the countable field. The coefficient in \eqref{eq:5} has geometric simple factors on a dense open by the six operations \cite[\S5.1]{F}. The other factor is constant. Pullback and tensor in \eqref{eq:4} give geometric simple factors on the total space. Taking a generically finite multisection and trace as in Lemma~\ref{test} proves geometric origin on $X$. This argument does not assert that a complex multiplicity space itself descends arithmetically.

\lab{Provenance}
ChatGPT (OpenAI) generated most of the text and assisted with developing and reviewing the arguments, searching the literature and writing the accompanying Python tests. The finite computations are consistency checks. The proposed proofs have not been formally verified or externally refereed.

\noindent\textbf{Author information.} Christopher D. Long,
\href{https://orcid.org/0009-0002-7614-381X}{ORCID 0009-0002-7614-381X},
\href{https://hexagonmath.org/users/user_e6a5337d-f0eb-40d3-a2e8-5c4b8666c014}{Hexagon profile}.
\begingroup\small\raggedright

\endgroup

\begin{thebibliography}{99}\raggedright\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\bibitem{A} Y. Andr\'e, \href{https://www.numdam.org/article/PMIHES_1996__83__5_0.pdf}{\emph{Pour une th\'eorie inconditionnelle des motifs}}, Publ. Math. IH\'ES 83 (1996), Theorem 0.6.2 and \S6.
\bibitem{II} D. Arinkin, D. Beraldo, J. Campbell, L. Chen, J. F\ae rgeman, D. Gaitsgory, K. Lin, S. Raskin and N. Rozenblyum, \emph{Proof of the geometric Langlands conjecture II: Kac--Moody localization and the FLE}, \arx{2405.03648}, v3, \S\S1, 9--11, 15 and Appendices B, C, H.
\bibitem{BD} A. Beilinson and V. Drinfeld, \href{https://math.uchicago.edu/~drinfeld/langlands/QuantizationHitchin.pdf}{\emph{Quantization of Hitchin's integrable system and Hecke eigensheaves}}, \S4, especially (241) and (249), and \S5.2.3.
\bibitem{RH} P. Deligne, \href{https://doi.org/10.1007/BFb0061194}{\emph{\'Equations diff\'erentielles \`a points singuliers r\'eguliers}}, Lecture Notes in Mathematics 163, Springer, 1970.
\bibitem{PL} P. Deligne, \emph{La conjecture de Weil. I}, Publ. Math. IHÉS 43 (1974), 273--307, \href{https://www.jmilne.org/math/Documents/DeligneWeilI.pdf}{(4.1)--(4.2), English translation}.
\bibitem{Del} P. Deligne, \href{https://doi.org/10.1007/BF02684692}{\emph{Théorie de Hodge II}}, Publ. Math. IHÉS 40 (1971), 5--57, 4.2.5--4.2.6 and 4.2.9(a).
\bibitem{EFK} P. Etingof, E. Frenkel and D. Kazhdan, \emph{Hecke operators and analytic Langlands correspondence for curves over local fields}, Duke Math. J. 172 (2023), 2015--2071, \arx{2103.01509}.
\bibitem{F} J. F\ae rgeman, \emph{Motivic realization of rigid $G$-local systems on curves and tamely ramified geometric Langlands}, \arx{2405.18268}, version 2.
\bibitem{FR} J. F\ae rgeman and S. Raskin, \emph{The Arinkin--Gaitsgory temperedness conjecture}, \arx{2108.02719}, v1, proof of Lemma 3.3.2.1, p.~10, n.~3.
\bibitem{FN} E. Frenkel and Ng\^o Bao Ch\^au, \emph{Geometrization of trace formulas}, \arx{1004.5323}, \S3.
\bibitem{FV} L. Fu and C. Vial, \emph{Distinguished cycles on varieties with motive of abelian type and the Section Property}, \arx{1709.05644}, \S5.3, Shioda--Katsura diagram.
\bibitem{Ker} D. Gaitsgory, \emph{Functors given by kernels, adjunctions and duality}, \arx{1303.2763v3}, \S3.4.
\bibitem{G} D. Gaitsgory, \emph{Outline of the proof of the geometric Langlands conjecture for $\GL(2)$}, \arx{1302.2506}, \S\S3--4 (general group formalism).
\bibitem{GL} D. Gaitsgory and S. Lysenko, \emph{Parameters and duality for the metaplectic geometric Langlands theory}, \arx{1608.00284v7}, \S\S6.3, 9.1 and 9.5.
\bibitem{GR} D. Gaitsgory and S. Raskin, \emph{Proof of the geometric Langlands conjecture}, I and V, \arx{2405.03599} and \arx{2409.09856}. Use I, Theorems 1.2.4 and 6.1.3, with the equivalence proved in V.
\bibitem{Gr} P. Griffiths, \emph{On the periods of certain rational integrals I, II}, Ann. of Math. 90 (1969), \href{https://doi.org/10.2307/1970746}{460--495} and \href{https://doi.org/10.2307/1970747}{496--541}.
\bibitem{SGA} A. Grothendieck et al., \emph{Rev\^etements \'etales et groupe fondamental (SGA 1)}, updated edition, \arx{math/0206203}.
\bibitem{HL} H.~A. Hamm and L\^e D\~ung Tr\'ang, \href{https://doi.org/10.24033/bsmf.2023}{\emph{Lefschetz theorems on quasi-projective varieties}}, Bull. Soc. Math. France 113 (1985), 123--142.
\bibitem{HMS} A. Huber and S. M\"uller-Stach, \href{https://home.mathematik.uni-freiburg.de/arithgeom/preprints/buch-alt/buch-v6.pdf}{\emph{Periods and Nori Motives}}, January 2017 text, Theorems 10.2.5 and 10.2.7--8, including Arapura's comparison.
\bibitem{J} E. Jacobsen, \emph{Malcev Completions, Hodge Theory, and Motives}, \arx{2205.13073}, especially equation (4) and Theorem 7.7.
\bibitem{JT} E. Jacobsen and L. Terenzi, \emph{A Comparison of Categories of Nori Motivic Sheaves}, \arx{2509.21476v2}, \S2, Lemma 2.17, Theorem 2.24, Corollary 5.15 and Remark 5.16.
\bibitem{LS} A. Langer and C. Simpson, \emph{Rank 3 rigid representations of projective fundamental groups}, \arx{1604.03252}, Proposition 2.10 and ensuing question.
\bibitem{GF} C. D. Long, \emph{Geometric Origin of Tensor Factors on Smooth Quasi-Projective Varieties}, \href{https://hexagonmath.org/2612.12768}{Hexagon 2612.12768}, proposed main theorem, curve case.
\bibitem{L} C. D. Long, \emph{Geometric Origin under Central Isogenies and Half-Spin Realization by Deformation}, \href{https://hexagonmath.org/2612.12098v1}{Hexagon 2612.12098v1}, 30 December 2026, especially Theorem 5 and Sections 3--6.
\bibitem{Q} C. D. Long, \emph{Geometric Realization of Half-Spin Representations of Quintic Surfaces}, \href{https://hexagonmath.org/2612.12064v1}{Hexagon 2612.12064v1}, \S\S8--9.
\bibitem{MLfirst} C. D. Long, \emph{Motivic Lifts from One Fiber and Spin Motives for Hypersurfaces}, \href{https://hexagonmath.org/2612.12766v1}{Hexagon 2612.12766v1}, \S3.
\bibitem{M} J. S. Milne, \href{https://www.jmilne.org/math/CourseNotes/CM.pdf}{\emph{Complex Multiplication}}, Chapters 3--5 and Corollary 7.10.
\bibitem{Mal} B. Nica, \href{https://www.math.mcgill.ca/bnica/threetheorems.pdf}{\emph{Three theorems on linear groups}}, p.~1 and proof of Mal'cev's theorem.
\bibitem{PM} S. Patrikis, \emph{Generalized Kuga--Satake theory and rigid local systems, I: the middle convolution}, \arx{1407.1942}.
\bibitem{P} S. Patrikis, \emph{Variations on a theorem of Tate}, \arx{1207.6724}, Conjecture 4.3.1 and following paragraph. See also \arx{1407.1941} and \arx{1604.05821}.
\bibitem{SK} T. Shioda and T. Katsura, \href{https://doi.org/10.2748/tmj/1178229881}{\emph{On Fermat varieties}}, Tohoku Math. J. 31 (1979), 97--115.
\bibitem{T} S. Tang, \href{https://doi.org/10.5802/jtnb.1157}{\emph{Motivic Galois representations valued in Spin groups}}, J. Théor. Nombres Bordeaux 33 (2021), 197--221, Theorem 1.1.
\end{thebibliography}
\end{document}